\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\I}{[0,1]}
\newcommand{\N}{\mathbb N}
\newcommand{\Nzero}{\mathbb N_0}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\Ret}{\mathcal R}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\CV}{\operatorname{CV}}
\newcommand{\hent}{h_{\mathrm{top}}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\RR}{\mathsf R}
\DeclareMathOperator{\Int}{int}

\title[Common periodic points of commuting interval maps]{Common periodic points of commuting interval maps}
\author{Luke Hammer}
\hypersetup{pdfauthor={\authors}}
\thanks{OpenAI's ChatGPT models discovered and proved all three main theorems
and formalized them in Lean~4. With minor human direction, GPT~5.6 found
the proof of Theorem~\ref{thm:pm} in about two weeks and formalized it
in about two days. Given that proof, GPT Astra~6.2 Ultra was asked to
determine whether two commuting continuous maps of the unit interval must
share a periodic point. With an average of six agents working concurrently,
it proved Theorems~\ref{thm:returns} and~\ref{thm:omega} in approximately
24~hours. Theorem~\ref{thm:returns} gives a negative answer. The same model
formalized both theorems in Lean~4 in a total of 30~minutes.}
\date{}
\begin{document}
\begin{abstract}
We construct pairs of commuting continuous self-maps of the compact interval
with disjoint periodic-point sets. More precisely, every finite union of
sets of positive multiples, including the empty union, is the set of
integers $n$ for which two commuting $n$th iterates have a common fixed
point. In the other direction, we show that if either generator has zero
topological entropy, the generators act as mutually inverse cyclic
permutations on a common finite orbit. We also establish a common
fixed-point theorem for two commuting maps that are each monotone on a
finite partition, with constant pieces allowed.
\end{abstract}
\maketitle

\section{Introduction}

Throughout, $I=\I$ and composition is written from right to left.
For a continuous map $f:I\to I$ put
$\Fix(f)=\{x:f(x)=x\}$ and
$\Per(f)=\bigcup_{n\ge1}\Fix(f^n)$.
For a commuting pair $f,g$ define its \emph{common return exponents} by
\[
 \Ret(f,g)=\{n\in\N:\Fix(f^n)\cap\Fix(g^n)\ne\varnothing\}.
\]
A point is periodic for both generators if and only if it belongs to
$\Fix(f^n)\cap\Fix(g^n)$ for some common $n$; hence
$\Per(f)\cap\Per(g)=\varnothing$ if and only if $\Ret(f,g)=\varnothing$.
Necessarily $n\in\Ret(f,g)$ implies $kn\in\Ret(f,g)$ for every $k\ge1$.

Boyce \cite{Boyce} and Huneke \cite{Huneke} constructed commuting
interval maps without a common fixed point. This left open the
possibility of a common periodic point, formulated explicitly by
Alikhani--Koopaei \cite[Conjecture 1.1]{AK1998}, revisited in
\cite{AK2003}, and included among the questions in
\cite[Problem 9.4]{Canovas}. Our first theorem answers that question.

\begin{theorem}[Prescribed common return exponents]\label{thm:returns}
For every finite set $D\subset\N$, including $D=\varnothing$, there are
commuting continuous maps $F,G:I\to I$ such that
\[
 \Ret(F,G)=\bigcup_{d\in D}d\N.
\]
In particular, there exist commuting continuous interval maps with
$\Per(F)\cap\Per(G)=\varnothing$.
\end{theorem}

For a continuous map $f$, denote the $\omega$-limit set of $x$ by
$\omega_f(x)$. The following is an independent positive result.

\begin{theorem}[A common cycle in the fixed set of the composition]
\label{thm:omega}
Let $f,g:I\to I$ be commuting continuous maps, and set $K=\Fix(fg)$.
Suppose that for each $x\in K$ with infinite $\omega_f(x)$ there exist
disjoint closed intervals $L_x,R_x\subset I$ with
\[
 f(L_x)\subset R_x,\qquad f(R_x)\subset L_x,\qquad
 \omega_f(x)\subset L_x\cup R_x.
\]
Then $K$ contains a finite orbit on which $f$ and $g$ act as mutually
inverse cyclic permutations. In particular, this conclusion holds if
$\hent(f)=0$ or $\hent(g)=0$.
\end{theorem}

A complementary regularity theorem shows that counterexamples to a
common fixed point cannot be finitely piecewise monotone in both
generators.

\begin{theorem}[The finite-piece fixed-point theorem]
\label{thm:pm}
Let $P,Q:I\to I$ be commuting continuous maps. If each is monotone
(not necessarily strictly) on every member of a finite interval
partition, then
\[
 \Fix(P)\cap\Fix(Q)\ne\varnothing.
\]
\end{theorem}

The strong-commutation version for strictly piecewise-monotone maps
was established by Anu\v{s}i\'{c} and Mouron
\cite[Corollary 5.24]{AnusicMouron}. Ordinary commutation is weaker.
Theorem~\ref{thm:pm} covers ordinary commutation and permits constant
branches. The contrast with Theorem~\ref{thm:returns} is sharp at the
level of finite versus unrestricted complexity of the generators.

The proof of Theorem~\ref{thm:returns} occupies
Sections~\ref{sec:nonempty} and~\ref{sec:empty}: the first uses finite
cell permutations, while the second constructs a compatible system of
maps on increasingly fine partitions. The dynamical criterion in
Theorem~\ref{thm:omega} is proved in Section~\ref{sec:omega}, and
Section~\ref{sec:finitepiece} proves the piecewise-monotone fixed-point
theorem using constant-slope factors and substitution dynamics.

The \href{https://github.com/volcanrb/Commuting-Monotone-maps/blob/a57e201b306354a7fe37785ba5d1e1f96a8b1922/COMMON_PERIODIC_POINTS.md}{index of Lean proofs}
links Theorems~\ref{thm:returns}--\ref{thm:pm} to their formal statements
and proofs.

\section{Prescribing nonempty common return exponents}\label{sec:nonempty}

\begin{proof}[Proof of Theorem~\ref{thm:returns} when $D\ne\varnothing$]
Set $m=\sum_{d\in D}d$. Partition $I$ into $2m$ equal closed cells,
colored alternately $1,2$ (with disjoint interiors). For each color,
choose a permutation $P$ of its $m$ cells having exactly one cycle of
length $d$ for each $d\in D$. The two permutations together define a
color-preserving permutation of all cells.

For each cell $J$, choose an affine embedding
$s_J:I\to\Int(J)$. For each cell $J$ choose a continuous decoder
$A_J:J\to I$ satisfying
\begin{equation}\label{eq:section-finite}
 A_Js_J=\id_I.
\end{equation}
At an endpoint $e$ of $J$ shared with the neighboring, opposite-color
cell $K$, prescribe
\begin{equation}\label{eq:end-finite}
 A_J(e)=s_{P(K)}(0).
\end{equation}
The values at an exterior endpoint may be prescribed arbitrarily.
Interpolation on the two components of $J\setminus s_J(I)$, joining
the endpoint marks to $0$ or $1$ at the appropriate end of the core,
produces a decoder with the stated properties.

For $i\in\{1,2\}$ define $F_i:I\to I$ on its own color-$i$ cells by
$F_i|_J=A_J$. On a cell $K$ of the other color require
\begin{equation}\label{eq:recursive-finite}
 F_i|_K=s_{P(K)}\,F_i\,A_K.
\end{equation}
Here and below, restrictions and identities are equalities of maps
with the indicated domains. To solve \eqref{eq:recursive-finite},
consider the closed subset of $C(I,I)$ consisting of maps with the
prescribed color-$i$ branches. It is nonempty: at each mixed endpoint,
the opposite-color branch is assigned the same required endpoint value,
so the remaining branches may be interpolated continuously.
The update in \eqref{eq:recursive-finite} preserves these endpoint
values. Indeed, at a junction between $J$ of color $i$ and $K$ of
the other color, $A_K(e)=s_{P(J)}(0)$ and
$F_i(s_{P(J)}(0))=0$ by \eqref{eq:section-finite}. Thus the updated
value on $K$ is $s_{P(K)}(0)=A_J(e)$.
The uniform distance between two updates is at most
\[
 q\|U-V\|_\infty,\qquad
 q:=\max_J\Lip(s_J)<1.
\]
Banach's theorem supplies the unique continuous $F_i$.

If $J$ has color $i$ and $j\ne i$, then, on $J$,
\[
 F_jF_i=F_jA_J,
 \qquad F_iF_j=F_i s_{P(J)}F_jA_J=F_jA_J.
\]
This proves $F_1F_2=F_2F_1$ on every cell.
Moreover, for a cell $J$ of color $i$ and $j\ne i$,
\begin{equation}\label{eq:opposite-inclusion}
 F_j(J)\subset s_{P(J)}(I)\subset\Int P(J).
\end{equation}
If $x$ is fixed by both $F_1^n$ and $F_2^n$, choose a cell $J$
containing $x$ and let $j$ be its opposite color. Iterating
\eqref{eq:opposite-inclusion} gives
$x=F_j^n(x)\in\Int P^n(J)$.
The point $x$ therefore lies in the interior of its original cell
and $P^n(J)=J$. Thus the cycle length of $J$, which belongs to $D$,
divides $n$.

Conversely, the affine contraction $s_J$ has a unique fixed point
$z_J\in\Int(J)$. By \eqref{eq:section-finite} the map of the same
color fixes $z_J$. The opposite-color relation is
\[
 F_j s_J=s_{P(J)}F_j,
\]
so $F_j(z_J)$ is the unique fixed point of $s_{P(J)}$ and is therefore
$z_{P(J)}$. Along a $P$-cycle of length $d$ this gives a common point
of return exponent $d$. All multiples of $d$ are return exponents.
The two inclusions prove the assertion.
\end{proof}

\section{Commuting maps without common periodic points}
\label{sec:empty}

The empty case cannot be obtained by omitting the cycles from the
finite construction. Instead we arrange that a hypothetical common
periodic point of exponent $n$ lifts, with the \emph{same} exponent,
to grades where the required cycle lengths grow without bound.

\subsection{Graded cells, successors, and sections}\label{subsec:cells}

Let $\Nzero=\{0,1,2,\dots\}$, let $v=(a,b)\in\Nzero^2$, and set
\[
 I_v=I,\qquad M_v=5^a7^b,\qquad
 e_1=(1,0),\quad e_2=(0,1).
\]
The index $v$ is a grade: the spaces $I_v$ are separate copies of $I$.
Put $\sigma(t)=\dist(t,2\mathbb Z)$; this is the triangular folding
map $\mathbb R\to I$, with period $2$. At grade $v$ define the closed
cells
\begin{equation}\label{eq:cell-charts}
 J_{v,\ell,k}=\chi_{v,\ell,k}(I),\qquad
 \chi_{v,\ell,k}(u)=
 \sigma\!\left(\frac{2k+(\ell+u)/4}{M_v}\right),
 \quad 0\le\ell\le3,\quad k\in\mathbb Z/M_v\mathbb Z.
\end{equation}
Each $\chi_{v,\ell,k}$ is an affine homeomorphism onto its cell,
possibly reversing orientation. These $4M_v$ cells tile $I_v$ with
disjoint interiors. For example, $\sigma(M_vx)$ maps every cell
homeomorphically onto the $\ell$th quarter of $I$.
Color $\ell=0,2$ by $1$, and $\ell=1,3$ by $2$. The distinguished
quarter for color $1$ is $\ell=2$; for color $2$ it is $\ell=1$.

For a color-$i$ cell $J$ set
\begin{equation}\label{eq:graded-sections}
 s_J:I_{v+e_i}\longrightarrow J,\qquad
 s_J(t)=\chi_J\!\left(\frac{1+t}{3}\right).
\end{equation}
Its image is the \emph{core} $\core J$; the other two closed thirds
are the \emph{shoulders}. The core has length $|J|/3$, and in
particular
\begin{equation}\label{eq:small-section}
 \Lip(s_J)=\frac{1}{12M_v}\le\frac1{12}.
\end{equation}

For $w\in\Nzero^2$, the projection $\pi_{v,w}$ of a cell of grade
$v+w$ to grade $v$ keeps $\ell$ and reduces $k$ modulo $M_v$.
If $d=M_{v+w}/M_v$ (always odd), then the standard fold
\begin{equation}\label{eq:standard-fold}
 \varphi_{v,w}:I_{v+w}\to I_v,\qquad
 \varphi_{v,w}(x)=\sigma(dx)
\end{equation}
maps each fine cell, its core, and its shoulders onto the projected
coarse cell and corresponding pieces, preserving the parameter $u$
in \eqref{eq:cell-charts}. This follows from
$\sigma(d\,\sigma(t))=\sigma(dt)$ for odd positive $d$.

For a grade $v=(a,b)$ express $k$ in Chinese-remainder coordinates
\[
 k_5=k\pmod{5^a},\qquad k_7=k\pmod{7^b}.
\]
Define a color-preserving \emph{successor} $P_v$ as follows:
\begin{align}\label{eq:successors}
 (2,k_5,k_7)&\longmapsto(2,k_5+1,0)&&\text{(color 1)},\\
 (1,k_5,k_7)&\longmapsto(1,0,k_7+1)&&\text{(color 2)},\nonumber
\end{align}
where active coordinates are reduced modulo $5^a$ or $7^b$,
respectively. Every other cell goes to the distinguished cell of
its own color with residue zero. The only cycles of $P_v$ have
length $5^a$ in color $1$ and $7^b$ in color $2$; all other cells
enter a cycle in one step. Directly from the coordinate rules,
\begin{equation}\label{eq:Pprojection}
 \pi_{v,w}P_{v+w}=P_v\pi_{v,w}.
\end{equation}

We also need a lift of a successor to a neighboring grade. If
$K$ is a cell of color $j\ne i$ at grade $v$, denote by
$\widehat P_{v,i}(K)$ the distinguished color-$j$ cell at grade
$v+e_i$ whose active coordinate is the active coordinate of
$P_v(K)$ and whose other coordinate is zero. Since increasing the
$i$th coordinate does not change the modulus active for color $j$,
this definition is unambiguous. It satisfies
\begin{equation}\label{eq:Phatprojection}
 \pi\widehat P(K)=\widehat P(\pi K)
\end{equation}
for compatible reductions (the grades are understood). The three
combinatorial identities \eqref{eq:Pprojection},
\eqref{eq:Phatprojection}, and preservation of the color are the
only properties of the successor labels used later.

\subsection{Decoders and explicit shoulder models}\label{subsec:decoders}

A cell $J$ of color $i$ at grade $v$ will have a continuous decoder
\begin{equation}\label{eq:decoder}
 A_J:J\longrightarrow I_{v+e_i},\qquad A_Js_J=\id_{I_{v+e_i}}.
\end{equation}
We first prescribe the endpoint values. If an endpoint $e$ of $J$
is shared with an opposite-color cell $K$, set
\begin{equation}\label{eq:decoder-mixed}
 A_J(e)=s_{\widehat P_{v,i}(K)}(0).
\end{equation}
At a junction of two same-color cells, and at a global endpoint of
$I_v$, set $A_J(e)=s_{K_*}(0)$, where $K_*$ is the distinguished
opposite-color cell of residue zero at grade $v+e_i$.
The two cells meeting at a same-color junction have the same
nondistinguished quarter and hence receive equal marks. Thus
adjacent decoders have compatible endpoint marks whenever such
compatibility will be needed.

The interpolation on each shoulder is chosen in a specific way.
Suppose its outer endpoint is marked by $s_H(0)$ for a cell $H$
in the decoder target. Write the mark in unfolded coordinates:
\begin{equation}\label{eq:beta}
 \beta=\frac{2k_H+(\ell_H+1/3)/4}{M_{v+e_i}},
 \qquad s_H(0)=\sigma(\beta).
\end{equation}
Choose the displayed real representative of $\beta$. Let
$E\in\{0,1\}$ be the decoder value required at the adjacent end
of the core (by \eqref{eq:decoder}, this is $0$ or $1$).
Let $B$ be the least integer $B\ge\beta$ satisfying
$\sigma(B)=1-E$. Parametrize the physical shoulder affinely by $[\beta,B+1]$,
sending $\beta$ to the outer endpoint and $B+1$ to the core
endpoint. In this
parameter define
\begin{equation}\label{eq:shoulder-decoder}
 A_J(t)=\sigma(t).
\end{equation}
The value at $\beta$ is the prescribed mark, the value at $B+1$
is $E$, and the final unit interval $[B,B+1]$ maps once across $I$.
Together with the inverse section on the core, this defines
$A_J$ continuously on the whole cell.

Here is a useful intrinsic form of the shoulder construction. Define
\begin{equation}\label{eq:q}
 q_{\beta,B}:[\beta,\infty)\longrightarrow[\beta,B+1]
\end{equation}
by fixing $[\beta,B+1]$ and, for $t\ge B$, selecting the unique
point of $[B,B+1]$ with the same $\sigma$-value as $t$.
This is well-defined, is $1$-Lipschitz, and satisfies
\begin{equation}\label{eq:qproperties}
 \sigma q_{\beta,B}=\sigma,\qquad
 q_{\beta,B}^{-1}(u)=\{u\}\quad(\beta\le u<B).
\end{equation}
The physical shoulder may be regarded as the quotient of the ray
$[\beta,\infty)$ obtained by identifying points of the tail
$[B,\infty)$ with equal $\sigma$-values. The quotient coordinate
is $q_{\beta,B}$, followed by affine rescaling to the physical
shoulder. The quotient description is what makes the inter-grade
compatibility argument below work.

\begin{lemma}[Compatibility of decoder marks]\label{lem:marks}
Let $w\in\{e_1,e_2,e_1+e_2\}$, let $J'$ be a cell of grade $v+w$,
and let $J=\pi_{v,w}J'$. On corresponding shoulders, write
$(\beta',B',E')$ and $(\beta,B,E)$ for the parameters in
\eqref{eq:beta}--\eqref{eq:shoulder-decoder}. If
$d=M_{v+w}/M_v$, then
\begin{equation}\label{eq:mark-comp}
 E'=E,\qquad d\beta'=\beta+2m\quad\text{for some }m\in\mathbb Z.
\end{equation}
\end{lemma}
\begin{proof}
The core coordinate $u$ is preserved under the standard fold,
so the decoder's required core-end value is the same $E$.
For a mixed junction, the incident opposite-color cell projects
to the incident opposite-color cell at the coarse grade. The
successor lift commutes with this projection by
\eqref{eq:Phatprojection}. At a same-color junction, its image
is either a same-color junction or a global endpoint: in both
cases the target mark is the distinguished opposite-color
residue-zero section. Global endpoints behave the same way,
since $d$ is odd. Thus the cell $H'$ defining the fine mark
projects to the cell $H$ defining the coarse mark, with the
same quarter index. In the target grades the degree is again
$d$, so the unfolded chart \eqref{eq:cell-charts} gives
\[
 d\frac{2k_{H'}+(\ell_H+1/3)/4}{M_{v+w+e_i}}
 =\frac{2k_H+(\ell_H+1/3)/4}{M_{v+e_i}}
   +2\frac{k_{H'}-k_H}{M_{v+e_i}}.
\]
The last quotient is an integer because the projected residue
is $k_H$. This is \eqref{eq:mark-comp}.
\end{proof}

\subsection{Admissible projection maps and their unfoldings}
\label{subsec:projections}

The notation in the next lemma makes the grades explicit. If
$w\in\Nzero^2$, a map from $I_{v+w}$ to $I_v$ has \emph{degree}
$d=M_{v+w}/M_v$.

\begin{definition}\label{def:admissible}
For $w\in\{e_1,e_2,e_1+e_2\}$, a continuous map
$r:I_{v+w}\to I_v$ is \emph{admissible} if it maps each fine
cell, core, and shoulder into the respective projected piece
and agrees with $\varphi_{v,w}(x)=\sigma(dx)$ at every endpoint
of every fine cell, core, and shoulder.
\end{definition}

The ordinary fold $\varphi_{v,w}$ is admissible. The following
construction separates the two delicate assertions needed later:
\emph{control of the contraction} and \emph{compatibility with
composition}.

\begin{lemma}[Canonical unfoldings]\label{lem:unfold}
An admissible $r:I_{v+w}\to I_v$ of degree $d$ has a unique
continuous unfolded map $H_r:\mathbb R\to\mathbb R$ such that
\begin{enumerate}[(i)]
\item $\sigma H_r(t)=r(\sigma t)$;
\item for every interval $U$ bounded by consecutive lifts of fine
cell or core endpoints, $H_r(U)\subset dU$;
\item $H_r(z)=dz$ at all such vertices.
\end{enumerate}
It satisfies
\begin{equation}\label{eq:H-period}
 H_r(t+2k)=H_r(t)+2dk\qquad(k\in\mathbb Z).
\end{equation}
If $r,\tilde r$ are admissible of the same grades, then
\begin{equation}\label{eq:H-isometric}
 \sup_{t\in\mathbb R}|H_r(t)-H_{\tilde r}(t)|
   =\|r-\tilde r\|_\infty.
\end{equation}
If $r$ and $s$ are composable admissible projections of
odd degrees $d_1,d_2$, their unfoldings satisfy
$H_{s r}=H_s H_r$.
\end{lemma}
\begin{proof}
The subdivision lifts of the cells and cores to $\mathbb R$
are aligned with the turning points of $\sigma$. For each
subdivision interval $U$, the interval $dU$ is contained in a
single monotonicity interval of $\sigma$; on it $\sigma$ is an
isometry onto the corresponding coarse piece. Thus (i) and
(ii) determine $H_r$ uniquely on $U$. At a common endpoint $z$
the admissible endpoint prescription gives $H_r(z)=dz$ from
both sides, proving (iii) and continuity. Translation by $2$
in the domain and by $2d$ in the range yields another lift
with the same prescriptions, giving \eqref{eq:H-period} by
uniqueness. On each $U$, the two values $H_r(t)$ and
$H_{\tilde r}(t)$ lie on the same monotonicity sheet of
$\sigma$. Their distance consequently equals
$|r(\sigma t)-\tilde r(\sigma t)|$. Taking suprema proves
\eqref{eq:H-isometric}.

For composition, $H_sH_r$ has the required folded values
and endpoint values. It also maps every fine subdivision
interval into its appropriately dilated interval, because
each of the two admissible maps preserves the corresponding
cells, cores, and shoulders. Uniqueness of the chosen sheets
then identifies it with $H_{sr}$.
\end{proof}

\begin{lemma}[Shoulder descent and functoriality]
\label{lem:shoulder-descent}
Let $J'$ be a color-$j$ cell at grade $v+w$ and
$J=\pi_{v,w}J'$. An admissible map
$r:I_{v+w+e_j}\to I_{v+e_j}$ induces, for each shoulder,
a continuous map from the shoulder of $J'$ into the
corresponding shoulder of $J$. The induced map agrees with
the standard fold at the shoulder endpoints and obeys
\begin{equation}\label{eq:shoulder-commutation}
 A_J\,\Theta(r)=r\,A_{J'}
\end{equation}
on that shoulder. The construction respects composition:
for composable admissible maps $r,s$,
\begin{equation}\label{eq:theta-functor}
 \Theta(s)\Theta(r)=\Theta(sr).
\end{equation}
With physical shoulder coordinates and the supremum norm,
the dependence on $r$ is Lipschitz with constant at most
$1/12$.
\end{lemma}
\begin{proof}
Write the matching fine and coarse shoulder parameters
as $(\beta',B',E)$ and $(\beta,B,E)$, and use
Lemma~\ref{lem:marks} to choose $m$ such that
$d\beta'=\beta+2m$. Let $H=H_r$, where here $r$
is the map between the \emph{decoder targets}, also of degree
$d$. In the unfolded coordinates the induced map is
\begin{equation}\label{eq:shoulder-formula}
 t\longmapsto
 q_{\beta,B}\bigl(H(t)-2m\bigr),
 \qquad\beta'\le t\le B'+1.
\end{equation}
After this formula, apply the affine map from
$[\beta,B+1]$ to the physical coarse shoulder.

Indeed, $\beta'$ is a subdivision vertex in the decoder
target. Hence $H(\beta')=d\beta'$ and the expression
inside $q$ starts at $\beta$. Since $H$ maps each
subdivision interval into its $d$-dilate, it cannot pass
backwards through a subdivision vertex: for every vertex
$z$ and every $t\ge z$, one has $H(t)\ge dz$.
At the integer $B'$ this gives
\[
 H(B')-2m=dB'-2m\ge\beta.
\]
The integer on the left has the same parity as $B'$ because
$d$ is odd. Since $E$ agrees in the two shoulder models,
its $\sigma$-value is $1-E$; by the defining minimality of
$B$, it is at least $B$. Therefore the whole fine tail
$[B',\infty)$ maps into the coarse tail $[B,\infty)$.
Formula \eqref{eq:shoulder-formula} is continuous, and its
initial value is $\beta$. At $B'+1$ its $\sigma$-value is
$E$, so the quotient coordinate is the terminal value
$B+1$. Thus the two physical endpoints are preserved.
Moreover,
\[
 \sigma\,q_{\beta,B}(H(t)-2m)
  =\sigma H(t)=r(\sigma t),
\]
which is exactly \eqref{eq:shoulder-commutation}.

We verify composition rather than appealing to an implicit
choice of lifts. For two successive degrees $d_1,d_2$, the
starting marks satisfy
\[
 d_1\beta''=\beta'+2m_1,\qquad
 d_2\beta'=\beta+2m_2,
\]
so $d_1d_2\beta''=\beta+2(m_2+d_2m_1)$.
By \eqref{eq:H-period}, the unreduced ray map for the
composite is
\[
 H_s(H_r(t))-2(m_2+d_2m_1)
   =H_s(H_r(t)-2m_1)-2m_2.
\]
Taking the intermediate quotient before applying $H_s$
changes this input only when it lies in the intermediate
tail. On that tail, the two inputs have the same
$\sigma$-value; their images under $H_s$ also have the
same $\sigma$-value, and both lie in the final tail.
The final quotient therefore identifies them. Outside the
intermediate tail, its quotient map is the identity.
This proves \eqref{eq:theta-functor} pointwise.

Finally, in \eqref{eq:shoulder-formula} the translation
$2m$ is independent of the admissible map; the unfolding
is an isometry in the supremum norm by
\eqref{eq:H-isometric}, and $q_{\beta,B}$ is
$1$-Lipschitz. The physical coarse shoulder has length
$1/(12M_v)\le1/12$, while the parameter interval
$[\beta,B+1]$ has length at least $1$. Hence its affine
rescaling has Lipschitz constant at most $1/12$. This is
the claimed bound.
\end{proof}

\begin{proposition}[Compatible projections]\label{prop:projections}
For every $w\in\{e_1,e_2,e_1+e_2\}$ and every grade $v$ there
exists an admissible projection
\[
 \RR^{(w)}_v:I_{v+w}\longrightarrow I_v
\]
such that, for every color-$j$ cell $J'$ at grade $v+w$,
with $J=\pi_{v,w}J'$, one has
\begin{align}
 \RR^{(w)}_v s_{J'}&=s_J\RR^{(w)}_{v+e_j},
   \label{eq:projection-section}\\
 A_J\RR^{(w)}_v|_{J'}&=\RR^{(w)}_{v+e_j}A_{J'}.
   \label{eq:projection-decoder}
\end{align}
The degree-$5$ and degree-$7$ families form commuting
squares:
\begin{equation}\label{eq:Rcommute}
 \RR^{(e_1)}_v\RR^{(e_2)}_{v+e_1}
  =\RR^{(e_2)}_v\RR^{(e_1)}_{v+e_2}
 \quad\text{on }I_{v+e_1+e_2}.
\end{equation}
\end{proposition}
\begin{proof}
Fix $w$. Consider the product, over all grades $v$, of the
spaces of admissible maps $I_{v+w}\to I_v$, with metric
\[
 d(\mathbf r,\widetilde{\mathbf r})
 =\sup_v\|r_v-\widetilde r_v\|_\infty.
\]
The product is nonempty (it contains the standard folds),
and is complete: each admissibility condition is closed under
uniform convergence, and all maps take values in $I$.

Define an update $\Phi_w$ on this product cell by cell.
For $J'$ of color $j$ at grade $v+w$, with coarse cell
$J=\pi_{v,w}J'$, set on the core
\begin{equation}\label{eq:update-core}
 (\Phi_w\mathbf r)_v s_{J'}
       =s_J r_{v+e_j}.
\end{equation}
On each shoulder use the map $\Theta(r_{v+e_j})$ of
Lemma~\ref{lem:shoulder-descent}. On both ends of each
piece these prescriptions agree with the standard fold;
thus they join continuously across cores, shoulders, and
neighboring cells. They still preserve the projected pieces,
so $\Phi_w$ maps the admissible product into itself.

On a core, \eqref{eq:update-core} and
\eqref{eq:small-section} yield a contraction factor at most
$1/12$; on a shoulder the same factor follows from
Lemma~\ref{lem:shoulder-descent}. Consequently,
\begin{equation}\label{eq:projection-contraction}
 d(\Phi_w\mathbf r,\Phi_w\widetilde{\mathbf r})
 \le\frac1{12}d(\mathbf r,\widetilde{\mathbf r}).
\end{equation}
There is a unique fixed family $\mathbf r=\{\RR^{(w)}_v\}_v$.
Its core definition gives \eqref{eq:projection-section},
and the shoulder descent identity together with
$A_Js_J=\id$ gives \eqref{eq:projection-decoder}.

We justify the commuting-square identity carefully. Consider
the two families of degree-$35$ maps
\[
 U_v=\RR^{(e_1)}_v\RR^{(e_2)}_{v+e_1},\qquad
 V_v=\RR^{(e_2)}_v\RR^{(e_1)}_{v+e_2}.
\]
Each family is admissible: the successive maps preserve
the relevant projected pieces and the prescribed endpoint
folds compose, since $\sigma(d_1\sigma(d_2x))
=\sigma(d_1d_2x)$ for odd degrees.
Substituting \eqref{eq:projection-section} twice shows
that $U$ and $V$ satisfy the degree-$35$ update equation
on every core. On shoulders, the update equation follows
from \eqref{eq:theta-functor}; in particular, the even
translations of the unfolded starting marks do not
introduce an extra shift. Thus both $U$ and $V$ are fixed
points of $\Phi_{e_1+e_2}$. By
\eqref{eq:projection-contraction} its fixed family is
unique, so $U_v=V_v$ for every $v$.
\end{proof}

\subsection{The decoder families and the commuting interval maps}
\label{subsec:gradedmaps}

\begin{proposition}\label{prop:gradedmaps}
For $i=1,2$ and all $v$ there are continuous maps
$D_{i,v}:I_v\to I_{v+e_i}$ such that
\begin{align}
 D_{i,v}|_J&=A_J &&(J\text{ has color }i),
   \label{eq:Ddirect}\\
 D_{i,v}|_K&=s_{\widehat P_{v,i}(K)}
       D_{i,v+e_j} A_K &&(K\text{ has color }j\ne i).
   \label{eq:Dindirect}
\end{align}
They satisfy the graded commutation and intertwining relations
\begin{align}
 D_{1,v+e_2}D_{2,v}&=D_{2,v+e_1}D_{1,v},
    \label{eq:Dcommute}\\
 \RR^{(w)}_{v+e_i}D_{i,v+w}&=D_{i,v}\RR^{(w)}_v,
 \qquad w\in\{e_1,e_2,e_1+e_2\}.
    \label{eq:DRintertwine}
\end{align}
\end{proposition}
\begin{proof}
For fixed $i$ start with families of continuous maps
$I_v\to I_{v+e_i}$ whose branches on color-$i$ cells are
the prescribed decoders and which match the values required
at their endpoints. They exist by interpolation; the
same-color junctions have equal decoder marks by construction.
Update all the opposite-color branches by
\eqref{eq:Dindirect}, keeping \eqref{eq:Ddirect} fixed.
At a mixed junction of a color-$i$ cell $J$ and an
opposite-color cell $K$, the latter has
$A_K(e)=s_{\widehat P_{v,j}(J)}(0)$. The inner
$D_{i,v+e_j}$ is a decoder on the indicated color-$i$
cell and sends this section value to $0$. The updated
branch on $K$ therefore takes the value
$s_{\widehat P_{v,i}(K)}(0)=A_J(e)$, as required.
At a same-color junction, both cells have the same
nondistinguished quarter and successor, hence the same
outer section; their decoder endpoint marks also agree.
The update is thus continuous. Its uniform contraction
factor is at most $1/12$ by \eqref{eq:small-section}.
Banach's theorem, applied simultaneously over all grades,
gives the unique family $D_{i,v}$.

For \eqref{eq:Dcommute}, take a cell $J$ of color $i$,
with $j\ne i$. One composition restricts to
$D_{j,v+e_i}A_J$. In the reverse composition,
$D_j|_J$ begins with an outer section of a color-$i$
cell, and the next $D_i$ cancels that section by
$A_Hs_H=\id$. The resulting expression is again
$D_{j,v+e_i}A_J$. This proves the identity on all cells.

For \eqref{eq:DRintertwine}, the two sides agree on
color-$i$ cells by \eqref{eq:projection-decoder}.
On a color-$j$ cell $K$ with $j\ne i$, substitute
\eqref{eq:Dindirect} on both sides, and use
\eqref{eq:projection-section} and
\eqref{eq:Phatprojection} to pull their common outer
section to grade $v$. After this outer section is removed,
the difference is precisely the difference between the
two sides of \eqref{eq:DRintertwine} one grade higher, at
$v+e_j$. Taking the supremum of the norms of these
differences over all grades gives
$\Delta\le(1/12)\Delta$, hence $\Delta=0$.
There is no circularity: this comparison is between
already constructed continuous families.
\end{proof}

Define maps on each grade by
\begin{equation}\label{eq:Fgraded}
 F_{i,v}:=\RR^{(e_i)}_vD_{i,v}:I_v\longrightarrow I_v.
\end{equation}

\begin{corollary}\label{cor:Fgraded}
The maps $F_{1,v}$ and $F_{2,v}$ commute at every grade,
and for either $i,j\in\{1,2\}$ one has
\begin{equation}\label{eq:DFintertwine}
 D_{i,v}F_{j,v}=F_{j,v+e_i}D_{i,v}.
\end{equation}
If $J$ is a color-$i$ cell and $j\ne i$, then
\begin{equation}\label{eq:graded-inclusion}
 F_{j,v}(J)\subset s_{P_v(J)}(I_{v+e_i})
                      \subset\Int P_v(J).
\end{equation}
\end{corollary}
\begin{proof}
To compare $F_1F_2$ and $F_2F_1$, move the decoder $D_i$
past the other projection using \eqref{eq:DRintertwine};
then use the commuting square \eqref{eq:Rcommute} for the
projections and \eqref{eq:Dcommute} for the decoders.
Exactly the same rearrangement, without completing a
square, gives \eqref{eq:DFintertwine}.
For \eqref{eq:graded-inclusion}, the opposite-color
formula \eqref{eq:Dindirect} places $D_{j,v}(J)$ inside
the section of $\widehat P_{v,j}(J)$; applying
$\RR^{(e_j)}_v$ and \eqref{eq:projection-section}
places the image inside the section of $P_v(J)$. Every
section lies strictly inside its target cell.
\end{proof}

\subsection{No common periodic points}\label{subsec:no-return}

\begin{proof}[Proof of Theorem~\ref{thm:returns} for $D=\varnothing$]
Set $F=F_{1,(0,0)}$ and $G=F_{2,(0,0)}$.
They commute by Corollary~\ref{cor:Fgraded}.
Suppose a point $x\in I_{(0,0)}$ is fixed by both $n$th
powers, where $n\ge1$. More generally, consider such a
point at some grade $v$. Choose a cell $J$ containing $x$
and let $i$ be its color, $j\ne i$. By
\eqref{eq:graded-inclusion},
\[
 x=F_{j,v}^{\,n}(x)\in\Int P_v^n(J).
\]
The cell containing $x$ is therefore unique, $x$ belongs
to its interior, and $P_v^n(J)=J$.
In particular, its successor cycle length divides $n$.

The union of color-$j$ cells is forward invariant under
$F_{i,v}$, again by \eqref{eq:graded-inclusion}, applied
with the colors interchanged. The $F_{i,v}$-orbit of $x$
returns to $x$ and therefore cannot enter this union.
Thus $F_{i,v}(x)$ has color $i$.
Now put $x'=D_{i,v}(x)\in I_{v+e_i}$.
By \eqref{eq:DFintertwine}, $x'$ is fixed by both
$F_{1,v+e_i}^{\,n}$ and $F_{2,v+e_i}^{\,n}$.
Moreover, $\RR^{(e_i)}_v(x')=F_{i,v}(x)$, and
$\RR^{(e_i)}_v$ preserves colors. Since the latter point
avoids the union of color-$j$ cells, $x'$ has color $i$.
We may repeat this argument at grades
$v+e_i,v+2e_i,\dots$, always preserving the exponent $n$
and color $i$.

Starting at $v=(0,0)$, the cell successor cycle at grade
$r e_1$ has length $5^r$ in color $1$, while at grade
$r e_2$ it has length $7^r$ in color $2$. We conclude
that either $5^r\mid n$ for all $r\ge0$ or
$7^r\mid n$ for all $r\ge0$, a contradiction.
Therefore $\Ret(F,G)=\varnothing$.
\end{proof}

\section{A common cycle under a limit-set hypothesis}
\label{sec:omega}

Theorem~\ref{thm:omega} is complementary to the preceding
construction. Alikhani--Koopaei's period theorem
\cite[Theorem 2.6]{AK1998} already implies the existence of a
common periodic point when one commuting generator has zero
entropy, because a zero-entropy interval map has only periods
that are powers of two \cite{Ruette}. Our conclusion locates a
common cycle in $\Fix(fg)$ and specifies the actions on it.
For related entropy bounds and the consequences of shared odd-part
periodic behavior, see C\'anovas and Linero \cite{CanovasLinero}.
For comparison, Bogatyi and Frolkina \cite[Theorem 1]{BF}
show that $\hent(fg)<\log 4$ forces a common \emph{fixed}
point.

\begin{proof}[Proof of Theorem~\ref{thm:omega}]
The interval fixed-point theorem gives
$K=\Fix(fg)\ne\varnothing$. Commutativity implies that
$K$ is forward invariant under both $f$ and $g$. On $K$,
\[
 f|_K\,g|_K=g|_K\,f|_K=\id_K;
\]
thus $T=f|_K$ is a homeomorphism of $K$ with inverse
$g|_K$. It is enough to prove that $T$ has a periodic
point: on its finite orbit $g=T^{-1}$ automatically.

Suppose $T$ has no periodic point. Every $\omega_f(x)$,
$x\in K$, is then infinite: a finite nonempty omega-limit
set is a periodic orbit, and it remains in $K$.
For each $x\in K$ choose an exchanged pair of disjoint
closed intervals $L_x,R_x$. Because the limit set is
infinite, some iterate $f^{n_x}(x)$ lies in the interior
of one of these intervals. By continuity this remains
true for all points of a relative neighborhood of $x$
in $K$. Compactness yields finitely many such
neighborhoods and corresponding exchanged pairs
$(L_j,R_j)$, $j=1,\dots,N$; order each pair so that
$L_j$ lies to the left of $R_j$.

For each $j$ choose a fixed point $c_j$ of $f$ strictly
between $L_j$ and $R_j$. Existence follows from the
intermediate value theorem: $f$ carries the left interval
to the right one and conversely. No fixed point of $f$
can lie in either member of any exchanged pair; hence
every $c_j$ is outside every $L_k\cup R_k$.

For $x\in K$, define the sign vector
\[
 s(x)=\bigl(s_1(x),\ldots,s_N(x)\bigr)\in\{-,+\}^N,
\]
where $s_j(x)$ is the eventual sign of $f^{2n}(x)-c_j$.
To see that the signs exist, choose one of the finite
neighborhoods containing $x$. Once an even iterate of
$x$ enters one interval of its exchanged pair, all later
even iterates remain in that interval. This interval
avoids every $c_j$, so each sign is eventually constant.
The same argument at a fixed finite entrance time shows
that the entire vector $s$ is locally constant on $K$.
Furthermore,
\[
 s(T^2x)=s(x),\qquad s(Tx)\ne s(x):
\]
the first equality removes two initial iterates; the
second follows from the cut $c_j$ associated with the
pair eventually containing the orbit, since $f$
exchanges that pair.

Choose a total order on the finite set $\{-,+\}^N$, and
put
\[
 A=\{x\in K:s(x)<s(Tx)\},\qquad B=K\setminus A.
\]
Because $s$ and $s\circ T$ are locally constant, $A,B$
are disjoint clopen subsets of $K$. They cover $K$;
moreover $T(A)=B$ and $T(B)=A$ by the displayed
relations. Both are nonempty.

We now use the commutativity and additivity properties of
the fixed-point index for maps of Euclidean neighborhood
retracts \cite{Dold}. Isolate $A$ and $B$ by disjoint
relatively open neighborhoods in $I$, containing no other
fixed points of $fg$. Since $f(A)=B$ and $g(B)=A$, the
local commutativity formula for $g\circ f$ near $A$ and
$f\circ g$ near $B$ gives
\begin{equation}\label{eq:index-equal}
 \operatorname{ind}(fg,A)=\operatorname{ind}(fg,B).
\end{equation}
(The notation means the index in any sufficiently small
isolating neighborhood; the local commutativity formula
applies to $f$ and $g$ on neighborhoods of these compact
fixed sets.) Additivity and normalization for an interval
self-map give
\[
 1=\operatorname{ind}(fg,I)
  =\operatorname{ind}(fg,A)+\operatorname{ind}(fg,B),
\]
contrary to \eqref{eq:index-equal}, since indices are
integers. Therefore $T$ has a periodic point.

For the last assertion, the zero-entropy structure theorem
for interval omega-limit sets, in the form recorded in
\cite[Proposition 5.24]{Ruette}, supplies exchanged
intervals for every infinite omega-limit set when
$\hent(f)=0$. If $\hent(g)=0$, interchange the roles of
$f$ and $g$; the finite orbit obtained is the same sort
of mutually inverse orbit in $\Fix(fg)$.
\end{proof}

\section{Common fixed points for piecewise-monotone maps}
\label{sec:finitepiece}

We turn to Theorem~\ref{thm:pm}. Here a \emph{piecewise-monotone}
map is continuous and monotone on each member of a finite interval
partition; constant pieces are allowed. A piecewise-linear map has
\emph{constant slope magnitude $C$} if every nondegenerate linear
piece has slope $+C$ or $-C$, where $C>0$.

The fixed set of a piecewise-monotone map need not have finitely many
components. For example, if $C_0$ is the middle-thirds Cantor set,
then the increasing interval map
$x\mapsto x+\tfrac12\dist(x,C_0)$ fixes exactly $C_0$.
Consequently, the proof cannot rely on the number of components of
individual fixed-point sets (compare \cite{Canovas}). Instead, we
first obtain a simultaneous constant-slope factor, then construct an
expanding path from a minimal counterexample. Finiteness of its
critical orbits leads to two substitutions, whose rigidity yields a
common fixed point. The argument draws on the constant-slope
semiconjugacy theorem \cite{AlsedaMisiurewicz}, fixed-point and entropy
results in \cite{BF}, and Durand's theorem on substitutions
\cite{Durand}.

\subsection{Minimal invariant intervals and a simultaneous
constant-slope factor}\label{subsec:factor}

Assume, toward a contradiction, that $P,Q$ satisfy the
hypotheses of Theorem~\ref{thm:pm} but have no common
fixed point. A common forward-invariant closed interval
means an interval $J$ with $P(J)\subset J$ and
$Q(J)\subset J$. The set of its ordered endpoint pairs is
closed in the compact square $I^2$. Minimize its length.
The minimizer is nondegenerate, since a degenerate one
would be a common fixed point. Its images under $P$ and
$Q$ are again common forward-invariant intervals by
commutativity. Minimality of the length implies that
both maps carry it \emph{onto} itself. After an affine
change of variable, we may therefore assume that
$P,Q:I\to I$ are surjective and there is no proper
nonempty common forward-invariant interval. We call this
last property \emph{minimality of the pair}; it is not
minimality in the usual pointwise dynamical sense.

Let $H=PQ$. By \cite[Theorem 1]{BF}, a pair without a
common fixed point satisfies
$\hent(H)\ge\log4>0$. Put
\[
 \lambda=e^{\hent(H)}>1.
\]
We recall how one obtains a semiconjugacy that works
simultaneously for $P$ and $Q$, rather than merely for
$H$.

Let $\mathscr M$ denote the real vector space of finite
signed nonatomic Borel measures on $I$. For a continuous
piecewise-monotone map $T$ define its branchwise pullback
$L_T\nu$ by prescribing, on an interval $[x,y]$ lying in
one monotonicity branch,
\begin{equation}\label{eq:measure-pullback}
 (L_T\nu)([x,y])=\nu(T([x,y])).
\end{equation}
This defines a measure first on each branch via its
continuous distribution function; adjoining branches
causes no ambiguity because the measures have no atoms.
Refining a branch partition does not alter the result.
Constant branches contribute zero. The chain rule on
common refinements gives
\begin{equation}\label{eq:transfer-chain}
 L_{ST}=L_TL_S.
\end{equation}
In particular, $L_P,L_Q,L_H$ commute, and
$L_PL_Q=L_QL_P=L_H$.

The constant-slope semiconjugacy theorem
\cite{AlsedaMisiurewicz} supplies a nondecreasing
surjection $\theta_0:I\to I$ such that on every
monotonicity branch of $H$,
\[
 |\theta_0(Hy)-\theta_0(Hx)|
   =\lambda|\theta_0(y)-\theta_0(x)|.
\]
The nonatomic probability measure determined by its
continuous distribution function is an eigenmeasure of
$L_H$ with eigenvalue $\lambda$. Thus the space
\[
 E=\ker(L_H-\lambda\id)\subset\mathscr M
\]
contains a probability measure.

\begin{lemma}[Finite-dimensional eigenmeasure space]
\label{lem:finiteE}
The space $E$ is finite-dimensional. Its set of positive
probability measures is a nonempty compact convex set
in the norm $\|F_\nu\|_\infty$, where
$F_\nu(x)=\nu([0,x])$.
\end{lemma}
\begin{proof}
Choose a monotonicity partition
$0=t_0<\cdots<t_s=1$ of $H$. The linear evaluation map
\[
 E\longrightarrow\mathbb R^{s+1},\qquad
 \nu\longmapsto(F_\nu(Ht_0),\ldots,F_\nu(Ht_s))
\]
is injective. Indeed, suppose every listed value is zero.
The identity $L_H\nu=\lambda\nu$ expresses
$\lambda F_\nu(x)$ as the signed sum of the masses of
images of the completed monotonicity branches preceding
$x$, together with the mass of the final partial image.
All completed terms vanish, because both endpoints of
each image occur among the displayed values. The last
term is $\pm F_\nu(Hx)$, because its other endpoint
also occurs there. Hence
\[
 \lambda\|F_\nu\|_\infty\le\|F_\nu\|_\infty,
\]
which forces $\nu=0$. Thus $\dim E\le s+1$.
The conditions $\nu\ge0$ and $\nu(I)=1$ are closed in
this finite-dimensional space. On this set
$0\le F_\nu\le1$, so it is bounded and therefore compact.
Convexity is immediate.
\end{proof}

\begin{proposition}[Simultaneous constant-slope reduction]
\label{prop:simultaneous}
There is a nondecreasing surjective semiconjugacy
$\theta:I\to I$ of the pair $(P,Q)$ onto commuting,
surjective piecewise-linear maps $(\overline P,\overline Q)$
with constant slope magnitudes $C,D>1$, respectively.
The factor pair still has no proper nonempty common
forward-invariant interval and no common fixed point.
\end{proposition}
\begin{proof}
By \eqref{eq:transfer-chain}, $L_P$ and $L_Q$ preserve
$E$, and their product on $E$ is $\lambda\id$.
On the compact convex set of probability measures in $E$,
consider
\[
 \mathcal T(\nu)=\frac{L_P\nu}{(L_P\nu)(I)}.
\]
The denominator is at least $1$: the images of the
monotonicity branches cover $I$ by surjectivity, and
$L_P\nu(I)$ is the sum of their nonnegative masses.
Thus $\mathcal T$ is continuous and maps the compact
convex set into itself. Brouwer's fixed-point theorem
(on its finite-dimensional affine hull) yields a
probability measure $\mu$ and $C>0$ such that
\[
 L_P\mu=C\mu,\qquad L_Q\mu=D\mu,
 \qquad CD=\lambda.
\]
Let $\theta(x)=\mu([0,x])$. It is a continuous
nondecreasing surjection. A fiber of $\theta$ is a
closed interval of zero $\mu$-measure. Split such a
fiber at the finitely many turns of $P$. By the
eigenmeasure identity, the image under $P$ of each
resulting subinterval has zero $\mu$-measure. Their
union is an interval, so $P$ sends the entire fiber
into a fiber of $\theta$. The same argument applies
to $Q$. Both maps consequently descend to continuous,
commuting maps $\overline P,\overline Q$ under $\theta$.
The branchwise increment identity
\eqref{eq:measure-pullback} gives
\[
 |\theta(Py)-\theta(Px)|=C|\theta(y)-\theta(x)|
\]
on each monotonicity branch of $P$, with the analogous
formula for $Q$ and $D$. Thus the descended maps are
piecewise-linear of constant slope magnitudes $C,D$.
They are surjective, since $P,Q$ and $\theta$ are.

If a closed interval is forward invariant for both
factor maps, its full preimage under $\theta$ is a
common forward-invariant closed interval upstairs.
Minimality therefore passes to the factor. A common
fixed point of the factor pair would be a proper
common invariant singleton, which is impossible.
Finally, a surjective interval map of constant slope
magnitude $c$ has total variation at least $1$, hence
$c\ge1$. If $c=1$, it is either the identity or the
reflection $x\mapsto1-x$. Each commutes with an interval
map only when there is a common fixed point: for the
identity take any fixed point of the other generator,
while for the reflection the point $1/2$ is fixed by
every commuting map. Hence $C,D>1$.
\end{proof}

\subsection{Minimal factors and invariant return intervals}
\label{subsec:minfactors}

We shall repeatedly use the following elementary property of
monotone semiconjugacies.

\begin{lemma}[Fixed points pass through monotone factors]
\label{lem:fixed-factor}
Suppose $\pi:I\to I$ is continuous, nondecreasing and
surjective, $\pi T=\overline T\pi$, and $T,\overline T$
are continuous interval maps. Then
\begin{equation}\label{eq:fixfactor}
 \Fix(\overline T)=\pi(\Fix(T)).
\end{equation}
\end{lemma}
\begin{proof}
The inclusion from right to left is immediate. If
$y\in\Fix(\overline T)$, the fiber $\pi^{-1}(y)$ is a
nonempty closed interval, and $T$ carries it into itself.
The intermediate value theorem gives a fixed point of
$T$ in that fiber.
\end{proof}

Take a minimal constant-slope counterexample $(P_0,Q_0)$
from Proposition~\ref{prop:simultaneous}. Let
\[
 \nu_0=\#\Fix(P_0Q_0),\qquad L=(2\nu_0)!.
\]
The number $\nu_0$ is finite and positive: $P_0Q_0$
is piecewise linear of constant slope magnitude greater
than $1$ and, as an interval self-map, has a fixed point.
Consider all minimal constant-slope counterexample pairs
obtained as nondecreasing factors of $(P_0,Q_0)$.
Their numbers $\#\Fix(P^{2L})$ are finite positive
integers, so one can choose a pair $(P,Q)$ minimizing
this number. Write
\[
 A=P^L,\qquad B=Q^L.
\]
Any further nondecreasing factor, followed if necessary
by Proposition~\ref{prop:simultaneous}, is among the
pairs compared in this minimization.

\begin{lemma}[No common return interval]\label{lem:noABinterval}
There is no proper nondegenerate closed interval
$J\subset I$ with $A(J)=J=B(J)$.
\end{lemma}
\begin{proof}
Suppose such a $J$ exists, and consider the finite
family of intervals
\[
 \mathscr J=\{P^iQ^j(J):0\le i,j<L\},
\]
with duplicate members identified. The relations
$P^L(J)=Q^L(J)=J$ and commutativity show that $P,Q$
permute this family. Moreover, their permutations
preserve and reflect intersections. For example,
$J_1\cap J_2\ne\varnothing$ implies
$P(J_1)\cap P(J_2)\ne\varnothing$. Conversely, if
$P(J_1)\cap P(J_2)\ne\varnothing$, applying $P^{L-1}$
and using $P^L(J_i)=J_i$ gives
$J_1\cap J_2\ne\varnothing$. The argument for $Q$
is identical.

Consequently the finite intersection graph of
$\mathscr J$ is vertex transitive: its vertices are the
intervals, two vertices are adjacent when they intersect,
and the commuting translations $P,Q$ act transitively.
Every connected vertex-transitive interval graph is
complete. To see this, choose a vertex whose interval
has the smallest right endpoint. All its neighbors
contain that endpoint and therefore meet each other;
by vertex transitivity the neighbors of every vertex
form a clique. A connected graph in which every vertex
has a clique as its neighborhood is complete, since a
shortest path between nonadjacent vertices would
contain two nonadjacent neighbors of an intermediate
vertex. If our intersection graph were connected, its
intervals would therefore meet pairwise and have a
common intersection by the one-dimensional Helly
property. That intersection would be a proper nonempty
common forward-invariant interval for $P,Q$, contrary
to minimality.

The graph thus has at least two components. By the same
argument each component is a clique. The union of its
member intervals is consequently a compact interval;
different component unions are disjoint. These
component intervals are permuted by both $P$ and $Q$.
Collapse every component interval to a point, using a
continuous nondecreasing piecewise-linear surjection
$\pi:I\to I$ whose slope is the same positive constant
on all complementary gaps. Since each nontrivial fiber
is mapped into another fiber by $P$ and by $Q$, both
maps descend through $\pi$ to commuting continuous
piecewise-monotone maps. Minimality passes to this
quotient, so the quotient pair has no common fixed
point. Apply Proposition~\ref{prop:simultaneous} to
obtain a further minimal constant-slope factor.

We show that the resulting factor has strictly fewer
fixed points of the $2L$th power of its first generator.
Since $A:J\to J$ is onto, $A^2$ has at least two fixed
points in $J$. For completeness, if an onto continuous
map $T:[u,v]\to[u,v]$ has more than one fixed point this
is obvious. If it has only one fixed point $z$, then
$u<z<v$, $T(x)>x$ to the left of $z$, and $T(x)<x$ to
its right; otherwise surjectivity fails at one endpoint.
Choose $a<z<b$ with $T(a)=v$ and $T(b)=u$, and then
$c\in[a,z)$ with $T(c)=b$. Since
$T^2(c)=u\le c$ and $T^2(u)\ge u$, the intermediate
value theorem yields a fixed point of $T^2$ in
$[u,c]$, distinct from $z$. Apply this to $T=A|_J$.

The first collapse identifies these two distinct fixed
points of $A^2=P^{2L}$. Under any subsequent
nondecreasing semiconjugacy, the fixed-point image
identity \eqref{eq:fixfactor} shows that no new fixed
points of the descended $2L$th iterate can appear.
Thus the final factor has strictly fewer than
$\#\Fix(P^{2L})$ fixed points, contradicting the
choice of $(P,Q)$.
\end{proof}

\subsection{An expanding path and multiplicative independence}
\label{subsec:ray}

Let the constant slope magnitudes of $P,Q$ be
$C,D>1$, so $A,B$ have slope magnitudes
\[
 a=C^L,\qquad b=D^L,
\]
respectively. The finite set $K=\Fix(PQ)$ has at least
two points: if $K$ consisted of one point, commutativity
would force both $P$ and $Q$ to fix it. By
Lemma~\ref{lem:fixed-factor} and the choice of the
original factor, $\#K\le\nu_0$.

Choose consecutive points of $K$. On the open gap
between them, $PQ(x)-x$ has constant sign. If this sign
is positive, choose the left endpoint $p$ and set
$\delta=+1$; otherwise choose the right endpoint and
set $\delta=-1$. Because $PQ$ has constant slope
magnitude $CD>1$, locally on the indicated side,
\begin{equation}\label{eq:Hlocal}
 PQ(p+\delta t)=p+\delta CD\,t
 \qquad(0\le t\ll1).
\end{equation}

We briefly explain why large equal powers of the two
maps fix this \emph{one-sided direction}, and not merely
the base point. Each generator permutes the points of
$K$, with the other as inverse, and is locally strictly
monotone on either side of every point of $K$.
It therefore acts on the finite set of one-sided germs
based at $K$. On the subset of germs fixed by $PQ$,
the induced actions of $P,Q$ are inverse permutations.
The selected germ in \eqref{eq:Hlocal} belongs to this
subset. There are at most $2\nu_0$ such germs, so
$L=(2\nu_0)!$ fixes every germ in the subset under
both generators. In particular,
\begin{equation}\label{eq:ABlocal}
 A(p+\delta t)=p+\delta a t,\qquad
 B(p+\delta t)=p+\delta b t
 \qquad(0\le t\ll1).
\end{equation}

Set $R=AB$ and $s=ab$. For $t\ge0$ define
\begin{equation}\label{eq:expandingray}
 \Psi(t)=R^n\!\left(p+\frac{\delta t}{s^n}\right)
\end{equation}
with any sufficiently large integer $n$.
This is independent of $n$: increasing $n$ by one
first applies $R$ within the neighborhood where
$R(p+\delta u)=p+\delta su$, and then applies the
previous iterate. The map $\Psi:[0,\infty)\to I$ is
continuous, locally piecewise linear and locally of
unit speed. Commutativity and \eqref{eq:ABlocal}
give the exact scaling identities
\begin{equation}\label{eq:scale}
 \Psi(at)=A\Psi(t),\qquad
 \Psi(bt)=B\Psi(t)\qquad(t\ge0).
\end{equation}
The image closure $J=\overline{\Psi([0,\infty))}$ is a
nondegenerate compact interval, since $\Psi$ is locally
of unit speed. Both $A$ and $B$ map $J$ onto itself by
\eqref{eq:scale}, because multiplication of the ray
parameter by $a$ or $b$ is onto $[0,\infty)$.
Lemma~\ref{lem:noABinterval} therefore gives
\begin{equation}\label{eq:Psi-onto}
 \overline{\Psi([0,\infty))}=I.
\end{equation}

\begin{lemma}[Independence of the two slopes]
\label{lem:independent}
The numbers $a,b$ are multiplicatively independent:
there are no positive integers $m,n$ with $a^m=b^n$.
\end{lemma}
\begin{proof}
If $a^m=b^n$, then \eqref{eq:scale} implies
$A^m\Psi(t)=B^n\Psi(t)$ for every $t$. By
\eqref{eq:Psi-onto} and continuity, $A^m=B^n$ on $I$.
Consequently $P^{Lm}=Q^{Ln}$. We recall the standard
inverse-limit obstruction to an equality of positive
powers in a commuting pair without a common fixed point.

Suppose $P^i=Q^j$ with $i,j>0$, and form
\[
 X=\varprojlim(I,PQ).
\]
Because $PQ$ is onto, this is an arc-like continuum:
finite coordinate projections give interval
approximations with fibers of arbitrarily small
diameter in the product metric. The coordinatewise
lifts $S,T$ of $P,Q$ commute on $X$ and satisfy
$ST=TS=\text{the invertible inverse-limit shift}$;
thus each of $S,T$ is a homeomorphism. We also have
$S^i=T^j$.

Write $(i,j)=d(u,v)$ with $u,v$ coprime and choose
$r,s\in\mathbb Z$ satisfying $rv+su=1$. Define
\[
 V=S^uT^{-v},\qquad U=S^rT^s.
\]
Then $V^d=\id$, $U$ commutes with the finite cyclic
group $\langle V\rangle$, and
\[
 S=U^vV^s,\qquad T=U^uV^{-r}.
\]
The finite-group fixed-point theorem for commuting
maps on arc-like continua
\cite[Theorem 3]{BF} supplies a point of $X$ fixed by
$U$ and $V$. It is fixed by both $S$ and $T$.
Its zeroth coordinate is a common fixed point of $P,Q$,
contrary to assumption. Therefore no positive powers
of $P$ and $Q$ can agree, and $a,b$ are independent.
\end{proof}

\subsection{Finite critical orbits and two substitutions}
\label{subsec:substitution}

For a surjective piecewise-linear map $T:I\to I$ with
nonzero slope magnitude, let $\Crit(T)$ consist of its
turning points and the two endpoints of $I$, and put
$\CV(T)=T(\Crit(T))$. These sets are finite.

\begin{lemma}[Critical values under composition]
\label{lem:CV}
For surjective piecewise-linear maps $S,T$ with nonzero
slope magnitudes,
\begin{equation}\label{eq:CVformula}
 \CV(ST)=\CV(S)\cup S(\CV(T)).
\end{equation}
\end{lemma}
\begin{proof}
Every turn of $ST$ is either a turn of $T$, whose image
under the composition lies in $S(\CV(T))$, or a
preimage under $T$ of a turn of $S$, whose image lies in
$\CV(S)$. Endpoint values also lie in the displayed
union. Conversely, a turn of $T$ survives the composition:
near such a point the image of $T$ approaches its
turning value from one side, on which $S$ is strictly
monotone, so $ST$ still turns there. Every interior
turning point of $S$ has a crossing preimage under $T$,
because $T$ is surjective and strictly piecewise
monotone; such a crossing produces a turn of $ST$.
Finally, every preimage of an endpoint of $I$ under $T$
is a turn or a domain endpoint, which accounts for the
endpoint critical values of $S$. This proves both
inclusions.
\end{proof}

Let
\[
 X_m=\bigcup_{0\le i<m} A^i\CV(A),\qquad
 Y_n=\bigcup_{0\le j<n} B^j\CV(B).
\]
Commutativity and Lemma~\ref{lem:CV} applied to
$A^mB^n=B^nA^m$ give
\begin{equation}\label{eq:critical-identity}
 X_m\cup A^mY_n=Y_n\cup B^nX_m,
 \qquad
 B(X_m)\setminus X_m\subset A^m\CV(B).
\end{equation}
The second inclusion is the first equality with $n=1$.

\begin{lemma}[Finite joint critical orbit]\label{lem:finitecritical}
The set
\[
 \bigcup_{i,j\ge0} A^iB^j
 \bigl(\Crit(A)\cup\Crit(B)\bigr)
\]
is finite.
\end{lemma}
\begin{proof}
We first show that
$X_\infty=\bigcup_{m\ge1}X_m$ is finite.
Otherwise, since it is the union of the forward
$A$-orbits of finitely many critical values, it
contains infinite $A$-orbits belonging to finitely many
\emph{tail classes}. Two infinite forward orbits are
in the same tail class if some forward iterates meet.
Take $w\in X_\infty$ with infinite $A$-orbit.
The point $Bw$ also has infinite $A$-orbit: otherwise
commutativity would map infinitely many distinct terms
of the orbit of $w$ into a finite set under $B$, contrary
to the fact that a nonzero-slope piecewise-linear map is
finite-to-one.

If $Bw\notin X_\infty$, choose $m_0$ with
$w\in X_m$ for every $m\ge m_0$. The inclusion in
\eqref{eq:critical-identity} then gives
$Bw\in A^m\CV(B)$ for every $m\ge m_0$.
Since $\CV(B)$ is finite, some critical value must
produce $Bw$ at two different positive iterates; thus
$Bw$ is periodic under $A$. This contradicts the
infinitude of its $A$-orbit. Therefore $Bw\in X_\infty$.
Commutativity also shows that $B$ induces a map on the
finite collection of infinite $A$-tail classes.
Some class returns to itself under a positive power
$B^r$. Choose $w$ in that class. There exist $u,v\ge0$
such that
\begin{equation}\label{eq:tail-relation}
 A^uB^r(w)=A^v(w).
\end{equation}
Applying $A^t$ for every $t\ge0$ yields equality of
the two piecewise-linear maps $A^uB^r$ and $A^v$
on the infinite set $\{A^t(w):t\ge0\}$. Two distinct
points of this set lie in one common linearity interval
of both maps. Comparing the absolute slopes on that
interval gives $a^u b^r=a^v$, contradicting
Lemma~\ref{lem:independent}. Thus $X_\infty$ is finite.
By symmetry, $Y_\infty=\bigcup_{n\ge1}Y_n$ is finite.

We record the finite-orbit consequences carefully.
If $z\in B(X_\infty)\setminus X_\infty$, the second
inclusion of \eqref{eq:critical-identity}, after
stabilization of $X_m$, puts $z$ in $A^m\CV(B)$ for
every sufficiently large $m$. Repeating the same
starting critical value shows that $z$ is
$A$-periodic. Thus, for some $k\ge1$,
\begin{equation}\label{eq:critical-fixA}
 B(X_\infty)\subset X_\infty\cup\Fix(A^k).
\end{equation}
The symmetric argument, increasing $k$ if necessary,
gives
\begin{equation}\label{eq:critical-fixB}
 A(Y_\infty)\subset Y_\infty\cup\Fix(B^k).
\end{equation}
The fixed-point sets in these formulas are finite,
because $A^k,B^k$ are piecewise linear with slope
magnitudes strictly greater than $1$.
They are invariant under both $A$ and $B$ by
commutativity.

Finally,
\begin{equation}\label{eq:critical-turn}
 B(\Crit(A))\subset\Crit(A)\cup\CV(B),\qquad
 A(\Crit(B))\subset\Crit(B)\cup\CV(A).
\end{equation}
For the first inclusion, if a point of $\Crit(A)$
is also a turn or endpoint for $B$, its image lies in
$\CV(B)$. Otherwise $B$ is locally one-to-one there;
the turn of $BA=AB$ forces a turn of $A$ at its
$B$-image. This proves the inclusion, and the second
is symmetric.

The finite set
\[
 W=\Crit(A)\cup\Crit(B)\cup X_\infty\cup Y_\infty
   \cup\Fix(A^k)\cup\Fix(B^k)
\]
is forward invariant under both maps, by
\eqref{eq:critical-fixA}--\eqref{eq:critical-turn}
and the definitions of $X_\infty,Y_\infty$.
It contains all the critical points, so their joint
forward orbit is finite.
\end{proof}

Enlarge the finite invariant set $W$ from the preceding
proof by the point $p$ fixed by $A,B$ in
\eqref{eq:ABlocal}. The resulting finite set of
\emph{vertices} is still forward invariant under $A,B$.
Its complementary intervals, with their two possible
orientations, are called \emph{directed edges}.
Because the turns of $A,B$ are vertices and vertices
map to vertices, each map replaces every directed edge
by a finite word of directed edges. Denote these
edge substitutions by $\tau_A,\tau_B$.

\begin{lemma}[A common substitutive itinerary]
\label{lem:word}
The expanding path $\Psi$ of \eqref{eq:expandingray}
traces an infinite word $\mathbf w$ of complete directed
edges, starting at $p$, with
\begin{equation}\label{eq:word-fixed}
 \tau_A(\mathbf w)=\mathbf w
   =\tau_B(\mathbf w).
\end{equation}
On the subalphabet of edges occurring in $\mathbf w$,
the incidence matrices of $\tau_A,\tau_B$ have spectral
radii $a,b$. A positive integer power of each of these
radii is a Perron number.
\end{lemma}
\begin{proof}
Every turn of $\Psi$ has a vertex value. Indeed,
$\Psi$ is built by applying iterates of $R=AB$ to a
short linear path from the vertex $p$. By
\eqref{eq:CVformula}, the critical values of such
iterates belong to the joint forward orbit of the
critical values of $A,B$, which is contained in $W$.
Thus, starting from $p$, $\Psi$ crosses complete
directed edges. Their minimum length is positive, so
there cannot be infinitely many crossings in finite
parameter time.

Write $\mathbf w$ for their sequence.
The scaling identities \eqref{eq:scale} say that the
path traced by $A\Psi(t)$ as $t$ increases is the same
as the path traced by $\Psi(at)$. The first path has
edge word $\tau_A(\mathbf w)$ and the second has edge
word $\mathbf w$. This proves the first equality in
\eqref{eq:word-fixed}; the second is identical.
Every edge appearing in the word has all of its
substitution edges appearing there as well, so the
subalphabet is invariant under both substitutions.

Let $\ell_e>0$ be the geometric length of the
underlying interval of a directed edge $e$. Each
substitution changes geometric length by its map's
constant slope magnitude. Consequently the strictly
positive vector $(\ell_e)$ is a right eigenvector of
each row-source incidence matrix, with eigenvalue
$a$, respectively $b$. A nonnegative matrix with a
strictly positive eigenvector has that eigenvalue as
its spectral radius. Furthermore the geometric length
of $\tau_A^n(e)$ is $a^n\ell_e$, and similarly for $B$;
thus both substitutions grow on every occurring letter.
Each nonnegative integral incidence matrix has an
irreducible diagonal block attaining the spectral
radius. Taking a positive power that removes the
period of such a block makes the corresponding
diagonal block primitive. Hence a positive power of
$a$, respectively $b$, is the Perron root of a
primitive integral matrix, and is a Perron number.
\end{proof}

Choose powers $r,s\ge1$ for which $a^r,b^s$ are
Perron numbers. They are still multiplicatively
independent by Lemma~\ref{lem:independent}. The word
$\mathbf w$ is fixed by $\tau_A^r$ and $\tau_B^s$,
whose incidence spectral radii are $a^r$ and $b^s$.
Durand's theorem \cite{Durand} for sequences
substitutive with respect to multiplicatively
independent Perron numbers implies that
$\mathbf w$ is ultimately periodic. Because its
letters record \emph{directed} edges, whose geometric
lengths are fixed, the path $\Psi$ is eventually
periodic in its real arclength parameter.

\subsection{Rigidity of the periodic tail}
\label{subsec:rigidity}

Let $\psi:\mathbb R\to I$ be the periodic extension of
the tail of $\Psi$, and let $\tau>0$ be its least period.
It is nonconstant and locally piecewise linear of unit
speed. Its image $J$ is a nondegenerate interval;
by \eqref{eq:scale}, $A(J)=J=B(J)$, since the image
of every sufficiently late tail is exactly $J$.
Lemma~\ref{lem:noABinterval} gives
\begin{equation}\label{eq:psi-surj}
 \psi(\mathbb R)=I.
\end{equation}

For all sufficiently large $t$, the scaling identities
read
$\psi(at)=A\psi(t)$ and $\psi(bt)=B\psi(t)$.
Since $\psi(t+\tau)=\psi(t)$, the numbers
$a\tau$ and $b\tau$ are eventual periods of $\psi$,
and hence global periods. They are integer multiples
of its least period, so
\begin{equation}\label{eq:abinteger}
 a,b\in\N,\qquad a,b>1.
\end{equation}
Now translate a given parameter by a sufficiently
large integer multiple of $\tau$. Because $a,b$ are
integers, this translation leaves both sides of each
scaling identity unchanged. We obtain
\begin{equation}\label{eq:global-scale}
 \psi(at)=A\psi(t),\qquad
 \psi(bt)=B\psi(t)\qquad(t\in\mathbb R).
\end{equation}

We use a rigidity principle for periodic unit-speed
paths. A proof is included because it is the step that
turns the eventual periodicity into global circle
symmetries.

\begin{lemma}[Rigidity of expanding periodic paths]
\label{lem:rigidity}
Let $u,v:\mathbb R\to I$ be nonconstant periodic,
locally piecewise-linear unit-speed paths. Suppose
that, for a continuous map $T:I\to I$ and $r>1$,
\[
 u(rt)=T(u(t)),\qquad v(rt)=T(v(t))
 \quad\text{for every }t\in\mathbb R.
\]
If $v(t)=u(\epsilon t+c)$ on some nonempty open
interval, with $\epsilon\in\{\pm1\}$, then the same
identity holds globally with possibly a different
translation constant. In particular, if $u,v$ are
surjective, they agree globally up to a translation
and possibly reversal of the parameter.
\end{lemma}
\begin{proof}
The scaling identities propagate the local agreement:
for each $n\ge0$,
\begin{equation}\label{eq:rigidity-dilate}
 v(t)=u(\epsilon t+r^nc)
 \quad\text{on }r^nJ,
\end{equation}
where $J$ is the original open interval. Choose the
midpoint $t_n$ of $r^nJ$. The intervals $r^nJ$ have
length tending to infinity. Pass to a subsequence for
which $t_n$ modulo a period of $v$, and
$\epsilon t_n+r^nc$ modulo a period of $u$, converge
to phases $x$ and $y$. For any fixed $h\in\mathbb R$,
$t_n+h\in r^nJ$ for all sufficiently large $n$.
Letting $n\to\infty$ in \eqref{eq:rigidity-dilate}
therefore gives
\[
 v(x+h)=u(y+\epsilon h)\qquad(h\in\mathbb R).
\]
This is a global parameter isometry.
If both paths are surjective, choose a common value
outside the finite sets of turning values of the paths
over one period. Each path crosses this value with
slope $+1$ or $-1$ at some regular parameter, so
local agreement under a parameter isometry exists.
Apply the first assertion.
\end{proof}

\begin{lemma}[Integer slopes and affine circle lifts]
\label{lem:circlelifts}
The original slope magnitudes $C,D$ are positive
integers. With the parameter circle normalized to
$\mathbb R/\mathbb Z$, there are integers $k,\ell$
with $|k|=C$, $|\ell|=D$ and constants
$\alpha,\beta\in\mathbb R/\mathbb Z$ such that
\begin{equation}\label{eq:circlelifts}
 P\psi(t)=\psi(kt+\alpha),\qquad
 Q\psi(t)=\psi(\ell t+\beta).
\end{equation}
The lifts commute modulo $1$.
\end{lemma}
\begin{proof}
Consider $u(t)=\psi(t)$ and
$v(t)=P\psi(t/C)$. Both are surjective periodic
locally unit-speed paths: away from finitely many
turning parameters, the slope magnitude of $v$ is
$C\cdot(1/C)=1$. By commutativity of $P$ and $A$,
and by \eqref{eq:global-scale},
\[
 v(at)=P\psi(at/C)=PA\psi(t/C)=Av(t).
\]
Lemma~\ref{lem:rigidity} gives
$v(t)=\psi(\epsilon t+c)$ on all of $\mathbb R$.
Because $C\tau$ is a period of $v$, and $v$ has the
same period group $\tau\mathbb Z$ as $\psi$, it follows
that $C\tau\in\tau\mathbb Z$; hence $C$ is an integer.
Rescaling the parameter yields
$P\psi(t)=\psi(\epsilon C t+c)$.
The same argument with $Q$ and $B$ shows that $D$ is
an integer and gives the second identity in
\eqref{eq:circlelifts}.

For the normalized circle, commutativity downstairs
implies that
\[
 \psi(k\ell t+k\beta+\alpha)
 =\psi(k\ell t+\ell\alpha+\beta)
\]
for every $t$. Thus the two constant offsets differ
by a period of $\psi$, proving that the affine lifts
commute modulo $1$.
\end{proof}

We finish the proof of the finite-piece theorem.
Because $\psi$ is surjective and locally unit-speed,
it has a strict local maximum, at which its two
one-sided slopes are $+1$ and $-1$. Thus $\psi$ has
local reflection symmetry about that parameter.
Applying Lemma~\ref{lem:rigidity} to the two paths
$u=v=\psi$, with the common dilation $a$ and map
$T=A$, promotes this local reflection to a global
reflection $\rho$ of the parameter circle satisfying
\begin{equation}\label{eq:reflection}
 \psi\rho=\psi.
\end{equation}
The reflection is unique modulo periods: two distinct
reflection symmetries would compose to a nontrivial
translation symmetry, contradicting minimality of the
period.

For either affine lift $L(t)=kt+\alpha$ of
\eqref{eq:circlelifts}, there is a reflection
$\rho'$ with $L\rho=\rho'L$. Since
\[
 \psi\rho' L=\psi L\rho=P\psi\rho=P\psi=\psi L
\]
and $L$ is onto the circle, $\psi\rho'=\psi$.
Uniqueness forces $\rho'=\rho$. Thus both affine
lifts commute with the reflection.
Choose its fixed point as the origin of the unit circle,
so $\rho(t)=-t$. A lift $L(t)=kt+\alpha$ commutes with
$\rho$ if and only if $2\alpha=0\pmod1$, and therefore
\begin{equation}\label{eq:half-offsets}
 \alpha,\beta\in\{0,\tfrac12\},\qquad
 (k-1)\beta=(\ell-1)\alpha\pmod1.
\end{equation}

Consider the three reflection orbits on the circle
\[
 \{0\},\qquad\{\tfrac14,\tfrac34\},\qquad\{\tfrac12\}.
\]
At least one is invariant under both lifts. Here is the
complete parity check. If $\alpha=\beta=0$, both
preserve $\{0\}$. If $\alpha=0,\beta=1/2$,
\eqref{eq:half-offsets} requires $k$ odd. The first
lift then preserves all three orbits; the second
preserves the middle orbit when $\ell$ is odd and
preserves $\{1/2\}$ when $\ell$ is even. The case
$\alpha=1/2,\beta=0$ is symmetric. If both offsets
are $1/2$, the congruence requires $k,\ell$ to have
the same parity: both preserve the middle orbit if
they are odd, and both preserve $\{1/2\}$ if they are
even.

The $\psi$-image of each such reflection orbit is a
single point, by \eqref{eq:reflection}. If that orbit
is preserved by both affine lifts, its image is fixed
by $P$ and $Q$ by \eqref{eq:circlelifts}. This contradicts the assumption that the factor pair has no
common fixed point, completing the proof of Theorem~\ref{thm:pm}.
\hfill\qedsymbol


\begin{thebibliography}{99}

\bibitem{AK1998}
A.~Alikhani--Koopaei,
\emph{On common fixed and periodic points of commuting functions},
Internat. J. Math. Math. Sci. \textbf{21} (1998), 269--276.
\href{https://doi.org/10.1155/S0161171298000386}{doi:10.1155/S0161171298000386}.

\bibitem{AK2003}
A.~Alikhani--Koopaei,
\emph{On common fixed points, periodic points, and recurrent points of continuous functions},
Internat. J. Math. Math. Sci. \textbf{2003} (2003), no.~39, 2465--2473.
\href{https://doi.org/10.1155/S0161171203205366}{doi:10.1155/S0161171203205366}.

\bibitem{AlsedaMisiurewicz}
Ll.~Alsed\`a and M.~Misiurewicz,
\emph{Semiconjugacy to a map of a constant slope},
Discrete Contin. Dyn. Syst. Ser. B \textbf{20} (2015), 3403--3413.
\href{https://doi.org/10.3934/dcdsb.2015.20.3403}{doi:10.3934/dcdsb.2015.20.3403}.

\bibitem{AnusicMouron}
A.~Anu\v{s}i\'{c} and C.~Mouron,
\emph{Strongly commuting interval maps},
Fund. Math. \textbf{257} (2022), 39--68.
\href{https://doi.org/10.4064/fm993-11-2021}{doi:10.4064/fm993-11-2021}.

\bibitem{BF}
S.~A.~Bogatyi and O.~D.~Frolkina,
\emph{A common fixed point of commuting mappings of a tree},
Vestnik Moskov. Univ. Ser.~1 Mat. Mekh. (2002), no.~6, 3--10;
English translation in Moscow Univ. Math. Bull. \textbf{57} (2002), no.~6, 1--8.
\url{https://www.mathnet.ru/eng/vmumm1423}.

\bibitem{Boyce}
W.~M.~Boyce,
\emph{Commuting functions with no common fixed point},
Trans. Amer. Math. Soc. \textbf{137} (1969), 77--92.
\href{https://doi.org/10.1090/S0002-9947-1969-0236331-5}{doi:10.1090/S0002-9947-1969-0236331-5}.

\bibitem{Canovas}
J.~S.~C\'anovas,
\emph{Combining the dynamics of discrete dynamical systems},
in \emph{Frontiers in the Study of Chaotic Dynamical Systems with Open Problems},
E.~Zeraoulia and J.~C.~Sprott, eds., World Scientific, 2011, Chapter~9.

\bibitem{CanovasLinero}
J.~S.~C\'anovas and A.~Linero,
\emph{On topological entropy of commuting interval maps},
Nonlinear Anal. \textbf{51} (2002), no.~7, 1159--1165.
\href{https://doi.org/10.1016/S0362-546X(01)00885-9}{doi:10.1016/S0362-546X(01)00885-9}.

\bibitem{Dold}
A.~Dold,
\emph{Fixed point index and fixed point theorem for Euclidean neighborhood retracts},
Topology \textbf{4} (1965), 1--8.

\bibitem{Durand}
F.~Durand,
\emph{Cobham's theorem for substitutions},
J. Eur. Math. Soc. \textbf{13} (2011), 1799--1814.
\href{https://doi.org/10.4171/JEMS/294}{doi:10.4171/JEMS/294}.

\bibitem{Huneke}
J.~P.~Huneke,
\emph{On common fixed points of commuting continuous functions on an interval},
Trans. Amer. Math. Soc. \textbf{139} (1969), 371--381.
\href{https://doi.org/10.1090/S0002-9947-1969-0237724-2}{doi:10.1090/S0002-9947-1969-0237724-2}.

\bibitem{Ruette}
S.~Ruette,
\emph{Chaos on the Interval}, University Lecture Series, vol.~67,
American Mathematical Society, Providence, 2017.
\href{https://doi.org/10.1090/ulect/067}{doi:10.1090/ulect/067}.

\end{thebibliography}
\end{document}